\documentclass[11pt]{amsart}
\pdfoutput=1

\usepackage[usenames,dvipsnames]{xcolor}   %

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}

\usepackage[letterpaper,margin=1in]{geometry}

\usepackage{lmodern}
\usepackage{microtype}
\usepackage{etoolbox}                 %
\usepackage{lettrine}

\usepackage{mathtools}
\usepackage{amsmath,amssymb,amsfonts,amsxtra,bm}
\usepackage{amsthm}
\usepackage{mathrsfs}
\usepackage{latexsym}
\usepackage{nicefrac}       %

\usepackage{booktabs}
\usepackage{makecell,multirow}       %
\usepackage{colortbl}
\usepackage{graphicx}
\usepackage{epstopdf}
\usepackage{float}
\floatstyle{plaintop}
\restylefloat{table}
\usepackage{footnote, tablefootnote}

\usepackage{enumitem}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{comment}
\usepackage{xspace}
\usepackage{url}
\usepackage[most]{tcolorbox}

\usepackage[round]{natbib}

\usepackage{hyperref}

\numberwithin{equation}{section}

\makeatletter

\definecolor{darkblue}{rgb}{0.0,0.0,0.65}
\definecolor{darkred}{rgb}{0.68,0.05,0.0}
\definecolor{darkgreen}{rgb}{0.0,0.29,0.29}
\definecolor{darkpurple}{rgb}{0.47,0.09,0.29}

\patchcmd{\section}{\scshape}{\fontfamily{ppl}\bfseries\scshape\selectfont}{}{%
  \PackageWarning{aiproofs}{Could not bold the section font; amsart may have changed}}

\newcommand{\aiauthor}{%
  \author[Suvrit Sra]{Suvrit Sra\textsuperscript{\normalfont*}}%
  \thanks{*\,TU Munich, Dept.~of Mathematics, School of CIT; Garching, Germany.
    Email: \texttt{s.sra@tum.de}.}}

\newcommand{\arxivlink}[1]{%
  \thanks{Also on arXiv: \url{https://arxiv.org/abs/#1}.}}
\newcommand{\preprintsfooter}[2]{%
  \def\ps@firstpage{\ps@plain
    \def\@oddfoot{\hfil\parbox[t]{\textwidth}{\centering\normalfont\scriptsize
      First public release: #2, as v1 in the author's preprint repository,
      \url{https://github.com/suvrit/preprints/tree/main/preprints/#1};
      every version is kept there with its timestamp.\\[3pt]\thepage}\hfil
      \global\topskip\normaltopskip}%
    \let\@evenfoot\@oddfoot
    \def\@oddhead{\@serieslogo\hss}%
    \let\@evenhead\@oddhead}}

\makeatother

\hypersetup{colorlinks=true,linkcolor=red!60!black,citecolor=green!48!black,urlcolor=blue!60!black}
\setlist{nosep,leftmargin=*}

\newcommand{\contriblabel}[1]{{\color{darkblue}\bfseries(#1)}}
\newlist{contributions}{enumerate}{1}
\setlist[contributions]{label=\contriblabel{\arabic*},ref=(\arabic*),
  leftmargin=2.4em,labelsep=0.5em,itemsep=1pt,topsep=2pt}

\newenvironment{aiusage}{\section*{AI usage}}{}

\newcommand{\aiacknowledgements}[1][]{%
  \section*{Acknowledgements}
  \if\relax\detokenize{#1}\relax\else #1\ \fi
  The author (SS) thanks the Alexander von Humboldt (AvH) Foundation for
  their generous support via a Humboldt Professorship in AI.%
}

\newcommand{\reals}{\mathbb{R}}

\newcommand{\nlsum}{\sum\nolimits}

\DeclareMathOperator{\trace}{tr}

\DeclareMathOperator{\supp}{supp}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\definecolor{cdarkred}{RGB}{180,70,30} %
\definecolor{cdarkgreen}{RGB}{0,130,0} %
\definecolor{azure}{RGB}{240,255,255}
\definecolor{cmidgreen}{RGB}{201,219,216}
\definecolor{clightgreen}{RGB}{200,255,200}
\definecolor{clightgray}{RGB}{240,240,240}
\definecolor{cmygreen}{RGB}{10,120,0}
\definecolor{cmyblue}{RGB}{50,50,255}
\definecolor{sblue}{RGB}{100,100,255}
\definecolor{cmypurple}{RGB}{150,50,180}
\definecolor{cmyred}{RGB}{238, 64,  0}
\definecolor{cdarkblue}{RGB}{30,75,170}
\definecolor{csharpred}{RGB}{255,0,0}

\tcbset{dashedrounded/.style={no borderline,borderline={0.5pt}{0pt}{dashed},arc=4pt}}
\tcbset{supporting/.style={colback=gray!8!white}}
\newtcolorbox{dashedbox}[1][]{
  before={\par\medskip\noindent},
  after={\par\medskip},
  colback=yellow!6!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=2pt,
  left=2pt,
  right=2pt,
  bottom=0pt,
  dashedrounded,
  #1
}

\newtcbox{\tcbmathbox}[1][]{
  nobeforeafter,
  colback=yellow!30!white,
  boxrule=0pt,
  enhanced jigsaw,
  top=0pt,
  left=1pt,
  right=1pt,
  bottom=0pt,
  borderline horizontal={0.5pt}{0pt}{dashed},
  borderline vertical={0.5pt}{0pt}{dashed},
  #1
}

\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Hess}{Hess}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\T}{\mathcal T}
\newcommand{\Z}{\mathcal Z}
\newcommand{\rg}{\mathbf g}
\newcommand{\nn}{\mathbf n}
\newcommand{\lie}{\mathcal L}
\newcommand{\Om}{\Omega}
\allowdisplaybreaks[2]
\hypersetup{pdftitle={A Short Account of Rigidity in the Spacetime Penrose Inequality},
  pdfauthor={Suvrit Sra}}

\begin{document}
\title[Rigidity in the Spacetime Penrose Inequality]{A Short Account of Rigidity\\ in the Spacetime Penrose Inequality}
\aiauthor
\date{}
\begin{abstract}
We give a short account of the equality case in the spacetime Penrose inequality, stated with the least area enclosing a marginally trapped boundary. Taking the inequality itself from recent work of OpenAI, we prove that equality forces the exterior of some least-area enclosure to be a slice of Schwarzschild spacetime. If the boundary is outermost, it is a single sphere and the whole exterior is such a slice. The boundary may have several components, each future or past trapped, and the data may have several ends. As in recent work of Howe, Huffman, Kohlmeyer and Kruer, the proof selects a minimizing enclosure of maximal volume. We then recognize Schwarzschild through the splitting theorem and the equality case of the Riemannian Penrose inequality.
\end{abstract}
\maketitle
\addtocontents{toc}{\protect\setcounter{tocdepth}{-1}}

\section{Introduction}\label{sec:intro}
We study the equality case of the spacetime Penrose inequality, which bounds the mass of an isolated gravitating system from below by the size of the black holes it contains \citep{Pen73}. The system is described by initial data $(M,g,K)$, a Riemannian three-manifold with a symmetric two-tensor $K$ that stands for the second fundamental form of a spacelike hypersurface. We write $\tau=\trace_gK$ and define the energy density $\mu$ and the momentum density $J$ by
\begin{equation}\label{eq:constraints}
 2\mu=R_g+\tau^2-|K|^2,\qquad J=\dv_g(K-\tau g),
\end{equation}
where $R_g$ is the scalar curvature. The data satisfy the \emph{dominant energy condition} if $\mu\ge|J|$.

The black holes enter through the boundary. Let $M$ be connected, orientable and complete with nonempty compact smooth boundary $S$, and suppose that outside a compact set $M$ consists of finitely many asymptotically flat ends, in whose coordinates
\[
 g-\delta=O_2(r^{-q}),\qquad K=O_1(r^{-1-q}),\qquad q>\tfrac12,
\]
where the subscript counts the derivatives that decay accordingly. We fix one end and assume that its ADM energy $E$ and momentum $P$ are finite. Whenever $E>|P|$, its invariant mass is $m=(E^2-|P|^2)^{1/2}$. Let $\nu$ be the unit normal of $S$ into $M$ and $H=\dv_S\nu$ its mean curvature, positive on large spheres of the chosen end. We give each component $S_i$ of $S$ a sign $\epsilon_i\in\{1,-1\}$ and call $S_i$ \emph{marginal} if $H+\epsilon_i\trace_{S_i}K=0$, and \emph{weakly trapped} if $H+\epsilon_i\trace_{S_i}K\le0$. The sign $+1$ gives the usual future marginally outer trapped surfaces, and $-1$ the past ones.

What should play the role of the size? The area of $S$ itself is not the right quantity: \citet{Ben04} found spherically symmetric data for which the area of the apparent horizon violates the inequality. We therefore use the least area needed to enclose $S$. An \emph{enclosing cut} is the full boundary of a connected closed region of $M$ that contains the distant part of the chosen end. It is a smooth compact surface that may be disconnected and may coincide with parts of $S$. We let $A$ be the infimum of the areas of all enclosing cuts, with every component and every coincident part counted. The Penrose inequality then reads
\begin{equation}\label{eq:penrose}
 m\ge\sqrt{\frac{A}{16\pi}}.
\end{equation}
For $K=0$ it was proved by \citet{HI01} for connected horizons and by \citet{Bra01} in general; \citet{Mar09} surveys the history. For general $K$, OpenAI recently gave a proof that deforms the data to a metric to which the Riemannian inequality applies \citep{OA26a,OA26}, and \citet{BDKS26} treat data of a special form. We will use the following version, in which the sign may differ from component to component.

\begin{theorem}[{\citealt[Theorem~2.3]{OA26b}}]\label{thm:mass}
Let $(M,g,K)$ be as above with exactly one end, and suppose that the dominant energy condition holds and every component of $S$ is weakly trapped. Then $E>|P|$ and~\eqref{eq:penrose} holds.
\end{theorem}
The cited theorem also allows electric and magnetic fields, which are zero here. It appears in a preprint that has not been refereed, and our results depend on it. In Section~\ref{sec:selection} we deduce the case of several ends by cutting off all but one of them.

When does equality hold? Suppose that $S$ is future marginal, outermost in a strong sense, and already minimizes area, so that $|S|=A$. In this case OpenAI proved that the data form a slice of Schwarzschild spacetime \citep[Theorem~10.2]{OA26}. But the inequality only involves $A$, which may be attained far from $S$. For data with one end, \citet[Theorem~1.1]{HHKK26} treat equality for outermost $S$ without the condition $|S|=A$, and they also give a different proof of~\eqref{eq:penrose}. In this note we complete the picture with a short account of the equality case that starts from Theorem~\ref{thm:mass}. It allows several ends, and it also says what equality means when $S$ is not outermost.

\begin{dashedbox}
\begin{theorem}\label{thm:main}
Let $(M,g,K)$ be as above, possibly with several ends. Suppose that the dominant energy condition holds, that every component of $S$ is marginal, and that equality holds in~\eqref{eq:penrose}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is an enclosing cut $\Gamma$ of area $A$ that is a sphere, and the closed region outside $\Gamma$, with the metric and second fundamental form it inherits, embeds properly and smoothly as a spacelike hypersurface of the maximally extended Schwarzschild spacetime of mass $m$. The embedding takes $\Gamma$ to a cross-section of the future or past horizon or to the bifurcation sphere.
\item If in addition no sphere $\Sigma\subset M\setminus S$ that is an enclosing cut satisfies $H=\trace_\Sigma K=0$, then $\Gamma=S$. Thus $S$ is connected with $|S|=A$, the chosen end is the only end, and all of $(M,g,K)$ is a slice of Schwarzschild.
\end{enumerate}
\end{theorem}
\end{dashedbox}

The condition in (b) is a weak form of outermostness, since the spheres it excludes are marginal for both signs. In particular, the inequality~\eqref{eq:penrose} is strict if $S$ is outermost and disconnected.

Our proof varies the data at equality. Since Theorem~\ref{thm:mass} applies to nearby data as well, equality makes the mass minimal for the given least area. We therefore expect a Lagrange multiplier, and by an observation that goes back to \citet{Mon75} a multiplier of the constraints~\eqref{eq:constraints} is a Killing field of the spacetime that the data generate. This field should then identify the spacetime as Schwarzschild. The difficulty lies in the area. The first variation of $A$ involves \emph{all} minimizing enclosures at once, and the multiplier spreads over them as an unknown probability measure, which enters the equations for the Killing field as a source. OpenAI's hypotheses on $S$ serve to concentrate this measure on $S$.

Like \citet[Section~5]{HHKK26}, we concentrate it by a choice instead. Testing with variations that move the hypersurface in its normal direction, we find that the measure lives on those minimizing enclosures whose free part $\Sigma$ satisfies $\trace_\Sigma K=0$. This family is compact, so it has a member of maximal volume. We discard the region inside that member and repeat the argument on its exterior, where the same mass and the same least area occur. Any enclosure that could carry the new measure would also have been available before, and by maximality it is the boundary we chose. The new multiplier is thus concentrated on a single surface $\Gamma$, and the area term becomes a boundary term.

From this point we follow the Killing field from $\Gamma$ to infinity. The coefficient of the total area gives every component of $\Gamma$ the same surface gravity $1/(4m)$, and an integral identity shows that the field is hypersurface orthogonal. Both steps follow \citet[Sections~11 and~12]{OA26}. It remains to recognize a static space whose boundary is $\Gamma$, and here we take a different route. OpenAI pass to a conformal double and use spinors, and Howe et al.\ appeal to a classification theorem for static vacuum black holes. We instead add a circle, which turns the static equations into Ricci flatness, and we use the splitting theorem of \citet{CG71} to show that the space has no hidden ends. We can then apply the equality case of the Riemannian Penrose inequality \citep[Theorem~1.4]{BL09}.

\section{Choosing a minimizing enclosure}\label{sec:selection}
At equality the least area may be attained by many surfaces at once. We replace the boundary by a single one of them, at which the first variation of area is an ordinary boundary term. \emph{Exterior data} are data $(N,g,K)$ as in Section~\ref{sec:intro} with exactly one end, dominant energy condition, and boundary $B$, each component $B_i$ of which carries a sign $\epsilon_i$. Let $A(B)$ be the least area enclosing $B$, and put
\[
 \theta=H+\epsilon_i\trace_{B_i}K\quad\text{on }B_i,\qquad F(a)=\sqrt{a/(16\pi)} .
\]
In this notation Theorem~\ref{thm:mass} says that
\begin{equation}\label{eq:mass}
 \theta\le0\ \text{on }B\quad\text{implies}\quad E>|P|\ \text{and}\ m\ge F(A(B)).
\end{equation}
Here $B$ need not be marginal, outermost or area minimizing. We will use this freedom, because perturbed data have none of these properties. \citet{OA26b} also assume that $\mu$ and $|J|$ are integrable. For us the integrability is automatic, since $2\mu$ is the divergence of the energy flux density up to $O(r^{-2-2q})$, the energy is finite, and $|J|\le\mu$.

If $M$ has several ends, we cut off every end other than the chosen one along a large sphere. The normal of such a sphere into the remaining region $N$ points toward the core, so
\[
 H=-2/r+O(r^{-1-q}),\qquad|\trace_{S_r}K|=O(r^{-1-q}),
\]
and large spheres $S_r$ have $H+|\trace_{S_r}K|<0$. The boundary $B$ of $N$ consists of $S$ and these \emph{auxiliary spheres}. A cut that encloses $B$ also encloses $S$, after a small outward push if it touches an auxiliary sphere. Thus $A(B)\ge A$, and by~\eqref{eq:mass}
\[
 m\ge F(A(B))\ge F(A).
\]
In particular, $E>|P|$ and~\eqref{eq:penrose} hold for several ends as well. Under the hypotheses of Theorem~\ref{thm:main} we have equality throughout, so $A(B)=A$, and we work on $N$ from now on.

\subsection*{The minimizing enclosures}
To use compactness, we replace cuts by the regions they enclose. We glue to $N$ along $B$ a second copy of a large compact part of $N$, close the outer sphere of that copy with a ball, and extend $g$ smoothly. In the resulting manifold $B$ bounds a compact obstacle $O$, and a cut enclosing $B$ bounds a compact region containing $O$. Let $\T_B$ be the family of bounded sets $T\supset O$ of least perimeter, modulo null sets. We write $\partial T$ for the frontier of $T$ and call $\partial T\setminus B$ its free part.

\begin{lemma}[Minimizing enclosures]\label{lem:min}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The least perimeter is $A(B)>0$. The family $\T_B$ is nonempty and compact in $L^1$, and its members have connected complements. Each frontier is a compact embedded $C^{1,1}$ surface that is smooth and minimal on its free part.
\item If $\Psi(x,\Pi)$ is continuous in the point $x$ and the tangent plane $\Pi$, then $T\mapsto\int_{\partial T}\Psi(x,T_x\partial T)\dd A$ is continuous on $\T_B$.
\item Let $g_s$ be a smooth path of metrics through $g$ with $\partial_sg_s=h$ at $s=0$ and uniform decay $O_1(r^{-q'})$ of $g_s-\delta$ for some $q'>0$. Then the least area $A_s$ has the right derivative
\[
 \frac{\mathrm d}{\mathrm ds}\Big|_{0^+}A_s=\min_{T\in\T_B}I_T(h),\qquad I_T(h)=\tfrac12\int_{\partial T}\trace_{\partial T}h\dd A .
\]
\item At a point outside $B$ all frontiers of members of $\T_B$ that pass through it have the same tangent plane. This plane is continuous on the union of the free parts, and that union is relatively closed in $N\setminus B$.
\end{enumerate}
\end{lemma}
The proof is in Appendix~\ref{app:min}. Parts (a)--(c) say that the area varies through a compact family, and (d) will prevent cancellation between different members of it.

\subsection*{The multiplier}
At equality the mass is as small as Theorem~\ref{thm:mass} allows, and we turn this minimality into an identity for first variations. The dominant energy condition says that
\[
 C(v):=2(\mu+J(v))\ge0\qquad\text{for all tangent vectors }|v|\le1,
\]
and we call $v$ \emph{active} if $C(v)=0$. When the metric varies by $h$, we transport $v$ isometrically, so that $v'=-\tfrac12h^\sharp v$, where $h^\sharp$ is the endomorphism $g^{-1}h$. We write $C'[V]$ and $\theta'[V]$ for the first variations of $C$ and $\theta$ along $V=(h,p)$, the variation of $(g,K)$.

We need enough variations to see the constraints, the boundary and the charges. Let $\mathcal V_0$ be spanned by all smooth compactly supported $(h,p)$ on $N$, arbitrary on $B$, and by
\begin{equation}\label{eq:proto}
 (\delta/r,0),\qquad \bigl(0,\,r^{-2}[a_in_j+a_jn_i-(\delta_{ij}-n_in_j)\,a\cdot n]\bigr),\qquad n=x/r,\ a\in\reals^3,
\end{equation}
cut off to the end. The tensors in~\eqref{eq:proto} solve the constraints linearized at flat space and change $(E,P)$ by $(\tfrac12,0)$ and $(0,\tfrac23a)$. We also need one variation that improves every constraint strictly.

\begin{lemma}[A strict direction]\label{lem:strict}
Let $0<\gamma<\min(q,1)$. There is a smooth $\phi>0$ on $N$ with $\partial_\nu\phi<0$ on $B$,
\[
 w:=-\Delta\phi-|K||\mathrm d\phi|>0,\qquad \phi=C_0(r^{-1}-r^{-1-\gamma})\ \text{near infinity}
\]
for some $C_0>0$. The variation $Q=(4\phi g,2\phi K)$ satisfies $C'[Q]\ge8w$ at active vectors and $\theta'[Q]=4\partial_\nu\phi$ where $\theta=0$.
\end{lemma}
The proof is in Appendix~\ref{app:variations}. We set $\mathcal V=\reals Q+\mathcal V_0$ and let $\ell(V)$ be the coefficient of $Q$ in $V$, which is unique because $C'[V]/w\to8\ell(V)$ along active vectors, or along all vectors after adding $4\ell(V)\phi C/w=o(1)$, as $r\to\infty$.

\begin{prop}[Multiplier]\label{prop:multiplier}
Suppose $\theta\le0$ on $B$ and $m=F(A(B))$. There are a probability measure $\varpi$ on $\T_B$, a nonnegative locally finite measure $\Lambda$ on the active vectors, a nonnegative finite measure $\zeta$ on $\{\theta=0\}\subset B$ and a number $z\ge0$ such that for every $V=(h,p)\in\mathcal V$
\begin{equation}\label{eq:M}
 16\pi m'[V]-\frac1{2m}\int_{\T_B}I_T(h)\dd\varpi(T)=\int C'[V]\dd\Lambda-\int_B\theta'[V]\dd\zeta+z\,\ell(V),
\end{equation}
where $m'[V]=(E\,E'[V]-P\cdot P'[V])/m$.
\end{prop}
\begin{proof}
We follow \citet[Lemma~11.3]{OA26}. To each $V$ we associate three continuous functions,
\[
 \frac{C'[V]}{w}\ \text{on active vectors},\qquad-\theta'[V]\ \text{on }\{\theta=0\},\qquad\frac1{2m}I_T(h)-16\pi m'[V]\ \text{on }\T_B .
\]
The set of active vectors is closed in the unit ball bundle. We add a point at infinity, where the first function takes the value $8\ell(V)$. It is continuous there, because the tensors in~\eqref{eq:proto} contribute $O(r^{-3-q})$ to $C'$ while $w$ is of order $r^{-3-\gamma}$. The three functions then live on one compact space.

We claim that they are not all strictly positive. Suppose they are, and write $V=\ell Q+V_0$ with $V_0=(h_0,p_0)$. The value at infinity gives $\ell>0$. We follow the path
\[
 g_s=(1+s\ell\phi)^4(g+sh_0),\qquad K_s=(1+s\ell\phi)^2(K+sp_0),
\]
whose tangent is $V$. In a compact region, $C$ and $-\theta$ stay nonnegative for small $s>0$, since they have positive derivative near their zeros and a positive minimum elsewhere. Near infinity the scaling law of $C$ (see~\eqref{eq:conf}) gives $(1+s\ell\phi)^4C_s=C+s(8\ell w+o(w))+O(s^2w)$ uniformly in $|v|\le1$, so $C_s\ge0$ there as well. Hence $m_s\ge F(A_s)$ by~\eqref{eq:mass}. On the other hand, by Lemma~\ref{lem:min}(c) and $16\pi F'(A(B))=1/(2m)$, positivity of the third function says that $16\pi(m_s-F(A_s))$ has negative right derivative at $s=0$, where it vanishes. This contradiction proves the claim.

The image of $\mathcal V$ is thus a linear space of continuous functions that misses the open cone of positive ones. By the Hahn--Banach and Riesz theorems there are nonnegative measures on the three pieces, not all zero, that annihilate it. The measure on $\T_B$ cannot vanish, because $Q$ is positive on the other two pieces. We normalize it to have mass one, divide the first measure by $w$, and collect the contribution of the point at infinity in $z$, which gives~\eqref{eq:M}.
\end{proof}

\subsection*{Normal variations}
To learn where $\varpi$ lives, we need variations that the right side of~\eqref{eq:M} does not see. Moving the hypersurface inside a spacetime with normal speed $f$ changes $g$ by $2fK$. In vacuum such a motion preserves the constraints. In the presence of matter we can still choose the ambient spacetime so that the active constraints do not change to first order.

\begin{lemma}[Normal variations, {\citealt[Lemma~11.4]{OA26}}]\label{lem:normal}
For every $f\in C_c^\infty(N\setminus B)$ there are smooth variations $V_\eta=(2fK,p_\eta)$ with supports in one compact subset of $N\setminus B$ such that $C'[V_\eta]\to0$ uniformly on the active vectors as $\eta\downarrow0$.
\end{lemma}
We include a proof in Appendix~\ref{app:variations}. Inserting $V_\eta$ in~\eqref{eq:M}, where the charges, $\theta'$ and $\ell$ vanish, and letting $\eta\downarrow0$ we get
\[
 \int_{\T_B}\int_{\partial T}f\,\trace_{\partial T}K\dd A\dd\varpi(T)=0\qquad\text{for all }f\in C_c^\infty(N\setminus B).
\]
Could the traces on different enclosures cancel here? By Lemma~\ref{lem:min}(d) they cannot: the trace $k_0=\trace_\Pi K$ over the common tangent plane is one continuous function on the closed union of the free parts. For a cutoff $\chi\ge0$ supported away from $B$, we extend $\chi k_0$ continuously, approximate it uniformly by test functions $f$, and obtain
\[
 \int_{\T_B}\int_{\partial T\setminus B}\chi(\trace_{\partial T}K)^2\dd A\dd\varpi(T)=0 .
\]
By Lemma~\ref{lem:min}(b) the inner integral is continuous in $T$. Letting $\chi$ exhaust $N\setminus B$, we conclude that $\varpi$ is carried by the compact family
\[
 \Z_B=\{T\in\T_B:\trace_{\partial T}K=0\ \text{on }\partial T\setminus B\},
\]
which is therefore nonempty.

\subsection*{The choice}
The family $\Z_B$ may still have many members. We now select one.

\begin{dashedbox}[supporting]
\begin{prop}[Selection]\label{prop:selection}
Suppose $m=F(A(B))$ and every component of $B$ is marginal or an auxiliary sphere with $H+|\trace_BK|<0$. Let $T_*\in\Z_B$ have maximal volume, let $\Gamma=\partial T_*$, and let $\Om$ be the closure of the complement of $T_*$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The surface $\Gamma$ is smooth. Each of its components is a marginal component of $B$ or lies in $N\setminus B$ and satisfies $H=\trace_\Gamma K=0$.
\item The data on $\Om$ are exterior data with marginal boundary $\Gamma$, where components in $N\setminus B$ may be given either sign. Moreover $|\Gamma|=A(\Gamma)=A(B)$, $m=F(A(\Gamma))$ and $H_\Gamma\ge0$.
\item The identity~\eqref{eq:M} on $\Om$ holds with $\varpi$ the unit mass at $\Gamma$, for some $\Lambda$, $\zeta$ and $z$.
\end{enumerate}
\end{prop}
\end{dashedbox}
\begin{proof}
A member of maximal volume exists because $\Z_B$ is compact in $L^1$.

\emph{\textbf{(a) Contact with $B$.}} On its free part $\Gamma$ is minimal with $\trace_\Gamma K=0$, so we only need to study points where $\Gamma$ touches a component $B_i$. There we write $\Gamma$ and $B_i$ as graphs $f\ge f_0$ over a common plane, with $f\in C^{1,1}$ and $f_0$ smooth. On the coincidence set the gradients agree, and since a Lipschitz function has zero derivative almost everywhere on its zero set, the second derivatives agree almost everywhere too.

Suppose first that $B_i$ is marginal. Then $H+\epsilon_i\trace_\Gamma K=0$ holds almost everywhere on $\Gamma$ near the contact point, on and off the coincidence set. Written for $f$, the equation is quasilinear elliptic and depends smoothly on the height and the gradient, so $f$ is smooth. The difference $f-f_0\ge0$ solves a linear elliptic equation and vanishes at the contact point. By the strong maximum principle it vanishes identically, so $\Gamma\cap B_i$ is open and closed in $B_i$, and $B_i$ is a component of $\Gamma$.

Suppose next that $B_i$ is an auxiliary sphere. Since $T_*$ may be enlarged, outward variations give $H_\Gamma\ge0$ almost everywhere, while $H<0$ on $B_i$. Hence the coincidence set is null and $\Gamma$ is minimal almost everywhere near the contact point. Then $f-f_0\ge0$ is a strict supersolution of a linear elliptic equation and cannot vanish in the interior. So $\Gamma$ does not touch the auxiliary spheres.

\emph{\textbf{(b) The exterior of $\Gamma$.}} By Lemma~\ref{lem:min}(a) the region $\Om$ is connected, and it has one end. A cut that encloses $\Gamma$ also encloses $B$, so its area is at least $A(B)=|\Gamma|$. The equalities in (b) follow, and $H_\Gamma\ge0$ follows from outward variations.

\emph{\textbf{(c) Uniqueness.}} We apply the results above to $\Om$, with the same ambient manifold and the larger obstacle $T_*$. By (b), $\T_\Gamma$ consists of the members of $\T_B$ that contain $T_*$. Let $T\in\Z_\Gamma$. We claim that $T\in\Z_B$. A point of $\partial T\setminus B$ lies either off $\Gamma$, where $\trace_{\partial T}K=0$ by definition of $\Z_\Gamma$, or on $\Gamma\setminus B$, where $\partial T$ and $\Gamma$ have the same tangent plane and the trace vanishes because $T_*\in\Z_B$. So the claim holds. Since $T\supset T_*$ and $T_*$ has maximal volume in $\Z_B$, we get $T=T_*$. Thus $\Z_\Gamma=\{T_*\}$, and the measure $\varpi$ of Proposition~\ref{prop:multiplier} on $\Om$, which is carried by $\Z_\Gamma$, is the unit mass at $T_*$.
\end{proof}

The choice of $T_*$ is that of \citet[Section~5.2]{HHKK26}. If $S$ is outermost and $|S|=A$, no choice is needed, and \citet[Lemma~11.5]{OA26} obtain (c) with $\Gamma=S$.

\section{The stationary field}\label{sec:field}
We now read the multiplier as a Killing field, following \citet[Section~11]{OA26}. Throughout this section we work on $\Om$ with boundary $\Gamma$, unit normal $\nu$ into $\Om$, and the identity~\eqref{eq:M} of Proposition~\ref{prop:selection}(c), whose area term is $\tfrac1{4m}\int_\Gamma\trace_\Gamma h\dd A$. The zeroth and first moments of $\Lambda$ in the fiber variable $v$ define a scalar and a vector field,
\[
 \int\psi u\dd V=\int\psi(x)\dd\Lambda(x,v),\qquad\int\alpha(X)\dd V=\int\alpha_x(v)\dd\Lambda(x,v),
\]
which a priori are only measures. Since $\Lambda\ge0$ is carried by active vectors with $|v|\le1$,
\begin{equation}\label{eq:causal}
 u\ge|X|,\qquad u\mu+J(X)=0 .
\end{equation}

\begin{prop}[Stationary field]\label{prop:field}
The fields $u$ and $X$ are smooth on $\Om$ up to $\Gamma$, and $u>0$ in the interior $\Om^\circ$. They satisfy
\begin{gather}
 \nabla_{(i}X_{j)}=-uK_{ij},\qquad \Delta u=-\dv(K(X,\cdot)),\label{eq:S}\\
 \Hess u=u(\Ric+\tau K-2K^2)-\lie_XK+X_{(i}J_{j)},\label{eq:Hu}
\end{gather}
and, for every $q_0\in(\tfrac12,1)$ with $q_0\le q$, $(u,X)=(E/m,-P/m)+O_2(r^{-q_0})$ at infinity. On each component of $\Gamma$, with its sign $\epsilon$,
\begin{equation}\label{eq:bdry}
 X=\epsilon u\nu,\qquad \partial_\nu u+K(X,\nu)=\kappa,\qquad \kappa=\frac1{4m},
\end{equation}
and either $u>0$ everywhere or $u=0$ everywhere.
\end{prop}
\begin{proof}
The proof is organized by the variations we insert in~\eqref{eq:M}.

\emph{\textbf{Interior variations.}} For $V$ compactly supported in $\Om^\circ$ the left side of~\eqref{eq:M} vanishes. Taking $V=(0,p)$ and integrating by parts we get
\[
 u(\tau g-K)_{ij}-\nabla_{(i}X_{j)}+(\dv X)g_{ij}=0 .
\]
Its trace is $\dv X=-u\tau$, which gives the first equation of~\eqref{eq:S}. The second follows from $V=(4\psi g,2\psi K)$, for which $\int C'[V]\dd\Lambda=8\int(-u\Delta\psi+K(X,\nabla\psi))\dd V$. Taking the divergence of the first equation we obtain
\[
 \Delta X_j+\Ric_{jk}X^k=(\tau\delta^i_j-2K_j{}^i)\nabla_iu+u(\nabla_j\tau-2\nabla^iK_{ij}).
\]
Both Laplacians are expressed through first derivatives, so elliptic regularity improves the measures $u,X$ step by step to smooth fields.

For $V=(h,0)$ we vary $\int[u(R+\tau^2-|K|^2)-\pi^{ij}(\lie_Xg)_{ij}]\dd V$ with $\pi=K-\tau g$, holding $u$, $X^i$ and $K_{ij}$ fixed. After integration by parts the integral is $2\int(u\mu+J(X))\dd V$, and we may vary the volume too because this integrand vanishes by~\eqref{eq:causal}. The isometric transport of $v$ adds $-\int h(X,J^\sharp)\dd V$. The result is
\begin{align*}
 0={}&\Hess u-\Delta u\,g-u\Ric+2u(K^2-\tau K)+u\mu g\\
 &+\lie_XK-(\dv X)K-[X(\tau)+K:\nabla X]g-X_{(i}J_{j)} .
\end{align*}
By~\eqref{eq:S} and~\eqref{eq:causal}, $\Delta u+X(\tau)=-J(X)-K:\nabla X=u(\mu+|K|^2)$, and the equation reduces to~\eqref{eq:Hu}. We keep its last term, which need not vanish where $|X|=u$.

\emph{\textbf{Continuation.}} By~\eqref{eq:S}, \eqref{eq:Hu} and the commutation of derivatives, every derivative of $Y=(u,X,\nabla u,\nabla X)$ is a linear homogeneous expression in $Y$ with smooth coefficients. Integrating this system along normal lines we extend $u,X$ smoothly to $\Gamma$. If $Y$ vanishes at a point of $\Om^\circ$, it vanishes identically.

\emph{\textbf{No constraint measure on $\Gamma$.}} The measure $\Lambda$ might also charge $\Gamma$. To exclude this, we use $V=(h,0)$ with $h$ and $\nabla h$ zero on $\Gamma$. All terms in~\eqref{eq:M} on $\Gamma$ vanish except $\int_\Gamma C'[V]\dd\Lambda$, and the smooth fields in the interior contribute nothing after integration by parts. With $s$ the distance to $\Gamma$, $C'[V]=-\partial_s^2\trace_\Gamma h$ on $\Gamma$, which is arbitrary. So $\Lambda$ does not charge $\Gamma$.

\emph{\textbf{Infinity.}} In the coordinates of the end, the first-order system gives $|\partial^2Z|\le Cr^{-1-q_0}|\partial Z|+Cr^{-2-q_0}|Z|$ for $Z=(u,X)$. By Gronwall's inequality $\partial Z=O(1)$, hence $\partial^2Z=O(r^{-1-q_0})$ and $\partial Z=B_0+O(r^{-q_0})$ with one constant matrix $B_0$. By $u\ge|X|$ the vector $B_0x$ lies in the future cone for every $x$, and so does $B_0(-x)$. Therefore $B_0=0$. Inserting this limit once more we get $\partial Z=O(r^{-2q_0})$, so $Z$ is bounded because $2q_0>1$, and then $Z=Z_\infty+O_2(r^{-q_0})$.

To find $Z_\infty=(u_\infty,X_\infty)$ we insert~\eqref{eq:proto} in~\eqref{eq:M} and integrate by parts on large balls. The remaining flux through the sphere of radius $r$ tends to $16\pi(u_\infty E'+X_\infty\cdot P')$. Since $E'$ and $P'$ are arbitrary, comparing with $16\pi m'$ gives $u_\infty=E/m$ and $X_\infty=-P/m$. In particular $u\not\equiv0$. If $u$ vanished at a point of $\Om^\circ$, then $\mathrm du=0$ there, and $|X|\le u$ would give $X=\nabla X=0$, so that $Y=0$. Hence $u>0$ in $\Om^\circ$.

\emph{\textbf{Boundary values.}} We next use variations that do not vanish on $\Gamma$. For $V=(0,p)$ the integration by parts leaves $\int_\Gamma(-2p(X_T,\nu)+2X_\nu\trace_\Gamma p)\dd A$, where $X_T$ is the tangential part of $X$ and $X_\nu=\langle X,\nu\rangle$, and $\theta'[V]=\epsilon\trace_\Gamma p$. Thus $X_T=0$ and $2X_\nu\dd A=\epsilon\dd\zeta$. For $V=(4\psi g,2\psi K)$ the area term is $\tfrac2m\int_\Gamma\psi\dd A$ and $\theta'[V]=4\partial_\nu\psi$, so
\[
 -\frac2m\int_\Gamma\psi\dd A=8\int_\Gamma[u\,\partial_\nu\psi-(\partial_\nu u+K(X,\nu))\psi]\dd A-4\int_\Gamma\partial_\nu\psi\dd\zeta .
\]
Since $\psi$ and $\partial_\nu\psi$ are independent on $\Gamma$, we get $\dd\zeta=2u\dd A$ and~\eqref{eq:bdry}. The constant $\kappa$ is the same on all components because~\eqref{eq:M} contains one multiple of the total area.

\emph{\textbf{The sign of $u$ on $\Gamma$.}} Finally we move $\Gamma$ itself. Let $Y_0$ be a compactly supported vector field equal to $\sigma\nu$ on $\Gamma$, and take $V=(\lie_{Y_0}g,\lie_{Y_0}K)$. At an active vector, $C'[V]$ is the derivative of a nonnegative function at a zero, and so vanishes in $\Om^\circ$. The area term gives $\int_\Gamma H\sigma\dd A$, and $\theta'[V]=L\sigma$ for a linear elliptic operator $L$ with principal part $-\Delta_\Gamma$. With $L^*$ its formal adjoint, \eqref{eq:M} becomes $2L^*u=H/(2m)\ge0$. By the strong maximum principle a nonnegative $u$ with $L^*u\ge0$ is positive or identically zero on each component of $\Gamma$.
\end{proof}

Equations~\eqref{eq:S} and~\eqref{eq:Hu} are the Killing initial data equations \citep{Mon75,BC96}, except for the term $X_{(i}J_{j)}$. We will need the behavior at $\Gamma$ of the squared Killing norm
\[
 W=u^2-|X|^2\ge0 .
\]
It vanishes on $\Gamma$ by~\eqref{eq:bdry}. Let $\alpha=X^\flat$ and let $s$ be the distance to $\Gamma$. Where $u>0$ on $\Gamma$, \eqref{eq:S} and~\eqref{eq:bdry} give
\begin{equation}\label{eq:dW}
 \mathrm dW=2\kappa u\,\mathrm ds=2\epsilon\kappa\alpha .
\end{equation}
Where $u=0$ on $\Gamma$, the field $X$ and its tangential derivatives vanish there, and then~\eqref{eq:S} gives $\nabla X=0$. So $u=sa$ with $a|_\Gamma=\kappa$, and $X=O(s^2)$. In both cases $W>0$ near $\Gamma$, away from $\Gamma$ itself.

\section{Recovering Schwarzschild}\label{sec:static}
It remains to recognize the stationary space we have found. The difficulty lies in the points of $\Om^\circ$ where $W=0$ and the Killing field is null, since the static geometry might open into a second end there. On $\reals\times\Om^\circ$ we consider
\[
 \rg=-u^2\mathrm dt^2+g_{ij}(\mathrm dx^i+X^i\mathrm dt)(\mathrm dx^j+X^j\mathrm dt),\qquad\xi=\partial_t=u\nn+X,
\]
where $\nn$ is the future unit normal of the slices. The field $\xi$ is Killing with $\rg(\xi,\xi)=-W$, and by~\eqref{eq:S} the slice $t=0$ has second fundamental form $-\lie_Xg/(2u)=K$.

\begin{lemma}[Matter]\label{lem:matter}
The Einstein tensor of $\rg$ is $\mu u^{-2}\xi^\flat\otimes\xi^\flat$, and $\mu W=0$. In particular $\Ric_\rg(\xi,\cdot)=0$, and $\rg$ is vacuum where $W>0$.
\end{lemma}
\begin{proof}
The Gauss--Codazzi equations and the formula for the normal derivative of $K$ give
\[
 \Ric_{\rg,ij}=\Ric_{ij}+\tau K_{ij}-2(K^2)_{ij}-u^{-1}(\lie_XK+\Hess u)_{ij},\quad
 R_\rg=R+\tau^2+|K|^2-2u^{-1}(\Delta u+X(\tau)).
\]
We insert~\eqref{eq:Hu} and $\Delta u+X(\tau)=u(\mu+|K|^2)$, and find that $R_\rg=0$ and that the spatial part of the Einstein tensor is $-u^{-1}X_{(i}J_{j)}$. Its other components are $\mu$ and $J$ by~\eqref{eq:constraints}. Where $\mu>0$, \eqref{eq:causal} and $|J|\le\mu$ force $|X|=u$ and $J=-\mu X^\flat/u$, and where $\mu=0$ also $J=0$. Both cases give the stated form, and $W\xi^\flat\mu=0$.
\end{proof}

\subsection*{The field is hypersurface orthogonal}
On $\{W>0\}$ we put $\mathcal A=\alpha/W$ and
\begin{equation}\label{eq:static}
 h=g+W^{-1}\alpha\otimes\alpha,\qquad\lambda=\sqrt W,\qquad\text{so that}\qquad\rg=-W(\mathrm dt-\mathcal A)^2+h .
\end{equation}
The field $\xi$ is orthogonal to hypersurfaces precisely if $\mathrm d\mathcal A=0$. We prove this identity by integrating a divergence, as in \citet[Lemmas~12.4 and~12.5]{OA26}. About the set $\{W=0\}$ in $\Om^\circ$ we only know that it is compact, and a logarithmic estimate controls its contribution. Let $\mathsf H=g^{-1}-u^{-2}X\otimes X$, which is the inverse of $h$ where $W>0$ and is nonnegative everywhere. Near $\{W=0\}\cap\Om^\circ$ we have $|X|>0$, and we write $\mathrm d_\perp$ for the part of a differential orthogonal to $X$.

\begin{lemma}[Logarithmic estimate]\label{lem:log}
Near every zero of $W$ in $\Om^\circ$, $\mathrm d_\perp\log W$ is square integrable on $\{W>0\}$.
\end{lemma}
\begin{proof}
Let $D=\nabla\xi^\flat$, which is skew. By the Killing equation and Lemma~\ref{lem:matter} we have $\Box_\rg W=-2D_{\beta\gamma}D^{\beta\gamma}$, which on the slice reads $u^{-1}\dv(u\mathsf H\,\mathrm dW)=-2D_{\beta\gamma}D^{\beta\gamma}$. Let $e=X/|X|$, and let $e_1,e_2$ complete $e$ to an orthonormal frame. Since $\partial_iW=-2(uD_{i\nn}+|X|D_{ie})$, we can eliminate the components $D_{i\nn}$ and obtain
\[
 D_{\beta\gamma}D^{\beta\gamma}=\nlsum_{a,b}D_{ab}^2+\frac{2W}{u^2}\nlsum_aD_{ae}^2-\frac{2|X|}{u^2}\nlsum_a(e_aW)D_{ae}-\frac{|\mathrm dW|^2}{2u^2} .
\]
The first two sums are nonnegative. Since $W\ge0$ is smooth, Taylor's formula gives $|\mathrm dW|^2\le C_1W$ nearby. Hence $u^{-1}\dv(u\mathsf H\,\mathrm dW)\le C_2(W+|\mathrm d_\perp W|)$. We multiply by $u\eta^2/(W+\delta)$, where $\eta$ is a cutoff and $\delta>0$, and integrate:
\[
 \int\frac{u\eta^2\mathsf H(\mathrm dW,\mathrm dW)}{(W+\delta)^2}\dd V\le C_2\int\frac{u\eta^2(W+|\mathrm d_\perp W|)}{W+\delta}\dd V+2\int\frac{u\eta\,|\mathsf H(\mathrm d\eta,\mathrm dW)|}{W+\delta}\dd V .
\]
Since $|\mathrm d_\perp W|^2\le \mathsf H(\mathrm dW,\mathrm dW)$, Young's inequality absorbs half of the left side and leaves a bound independent of $\delta$. We let $\delta\downarrow0$.
\end{proof}

\begin{prop}[Vanishing twist]\label{prop:twist}
We have $\mathrm d\mathcal A=0$ on $\{W>0\}$.
\end{prop}
\begin{proof}
Let $\mathcal F=\mathrm d\mathcal A$. The Killing equation and $\Ric_\rg(\xi,\cdot)=0$ give $\nabla_iQ^{ij}=0$ for $Q^{ij}=uW\mathsf H^{ik}\mathsf H^{jl}\mathcal F_{kl}$. Contracting with $\mathcal A$ we find
\begin{equation}\label{eq:flux}
 (Q\mathcal A)_i=u^{-1}\bigl[X^j(\mathrm d\alpha)_{ij}-|X|^2(\mathrm d_\perp\log W)_i\bigr],
\end{equation}
a covector orthogonal to $X$, with the last term read as zero where $X=0$. By Proposition~\ref{prop:field}, $\mathcal A=\mathcal A_\infty+O_1(r^{-q_0})$ for a constant covector $\mathcal A_\infty$. Let $f$ be a smooth function equal to $\mathcal A_\infty\cdot x$ near infinity and zero elsewhere, and $\beta=\mathcal A-\mathrm df$. Since $Q$ is divergence free, for every cutoff $\chi\ge0$ supported in $\{W>0\}$
\[
 \tfrac12\int\chi\,uW\mathsf H^{ik}\mathsf H^{jl}\mathcal F_{ij}\mathcal F_{kl}\dd V=-\int\partial_i\chi\,Q^{ij}\beta_j\dd V .
\]
The left integrand is nonnegative. We show that the right side tends to zero as $\chi\uparrow1$.

Near the zeros of $W$ in $\Om^\circ$ we let $\chi$ be a function of $W/\delta$ that rises from $0$ to $1$ on $\delta<W<2\delta$. Since $Q\mathcal A$ is orthogonal to $X$, only $\mathrm d_\perp W$ enters, and by~\eqref{eq:flux} the integrand is at most $C(|\mathrm d_\perp\log W|+|\mathrm d_\perp\log W|^2)$ on a band that shrinks to the empty set. By Lemma~\ref{lem:log} and dominated convergence its integral tends to zero.

Near $\Gamma$ we cut off in the distance $s$. Where $u>0$ on $\Gamma$, \eqref{eq:dW} shows that $W$ is $s$ times a positive smooth function and $X/|X|=\epsilon\nu+O(s)$, so $\mathrm d_\perp\log W=O(1)$ and the normal component of~\eqref{eq:flux} is $O(s)$. Where $u=0$ on $\Gamma$, we have $X=O(s^2)$, $\mathrm d\alpha=O(s)$ and $\mathrm d\log W=O(1/s)$, so~\eqref{eq:flux} is $O(s^2)$. A cutoff on $a<s<2a$ therefore costs $o(1)$ as $a\downarrow0$.

At infinity $\beta=O(r^{-q_0})$ and $Q=O(r^{-1-q_0})$, so a cutoff on $R<r<2R$ costs $O(R^{1-2q_0})$. Hence the left integral vanishes on every compact subset of $\{W>0\}$, and $\mathcal F=0$ because $\mathsf H$ is positive definite there.
\end{proof}

\subsection*{There are no zeros inside}
Locally $\mathcal A$ is now a differential, and~\eqref{eq:static} is a static vacuum metric with time function $t-\int\mathcal A$. So on $\{W>0\}$
\begin{equation}\label{eq:vac}
 \Hess_h\lambda=\lambda\Ric_h,\qquad\Delta_h\lambda=0,\qquad R_h=0 .
\end{equation}
By the maximum principle, $\{W>0\}$ has no component on which $\lambda$ tends to zero at the whole frontier. Hence $\{W>0\}$ is connected, and $0<\lambda<1$ there because $\lambda\to1$ at infinity by Proposition~\ref{prop:field}.

\begin{lemma}[Completeness]\label{lem:complete}
The metric $h$ extends smoothly to $\Gamma$, in a smooth structure for which $\lambda$ is a boundary coordinate, and $\{W>0\}\cup\Gamma$ is complete. The boundary $\Gamma$ is totally geodesic for $h$, which induces on it the metric of $g$, and $|\mathrm d\lambda|_h=\kappa$ there.
\end{lemma}
\begin{proof}
Near a zero of $W$ in $\Om^\circ$, \eqref{eq:flux} with $Q=0$ bounds $|\mathrm d_\perp\log W|$, and $(eW)^2/(u^2W)$ is bounded because $|\mathrm dW|^2\le C_1W$. Since
\[
 |\mathrm d\log W|_h^2=|\mathrm d_\perp\log W|^2+\frac{(eW)^2}{u^2W},
\]
the function $\log W$ is Lipschitz for $h$, and such a zero lies at infinite distance. Near a component of $\Gamma$ with $u>0$ we use coordinates $(W,y)$. By~\eqref{eq:dW} we may write $\alpha=a\dd W+W\beta$ with $a|_\Gamma=\epsilon/(2\kappa)$. In the coordinates $(\lambda,y)$ the added term is $W^{-1}\alpha^2=(2a\dd\lambda+\lambda\beta)^2$, so $h$ is smooth and positive definite, induces $g|_\Gamma$, and has $|\mathrm d\lambda|_h=\kappa$. Near a component with $u=0$, $W=s^2a^2(1+O(s^2))$ with $a|_\Gamma=\kappa$ and $\alpha=O(s^2)$, and the same conclusions hold in the original coordinates. Since $h\ge g$, a path of finite $h$-length converges in $\Om$, and its limit is not an interior zero. Hence $h$ is complete. By continuity $\Hess_h\lambda=\lambda\Ric_h=0$ on $\Gamma$, so $\Gamma$ is totally geodesic.
\end{proof}

Could an interior zero of $W$ hide a second, complete end of $h$? We rule this out by adding a circle, which turns~\eqref{eq:vac} into Ricci flatness.

\begin{prop}[No hidden ends]\label{prop:noends}
We have $W>0$ in $\Om^\circ$.
\end{prop}
\begin{proof}
On $(\{W>0\}\cup\Gamma)\times S^1$ we consider $h+\kappa^{-2}\lambda^2\dd\vartheta^2$, where $\vartheta$ has period $2\pi$, and collapse the circles over $\Gamma$. Let $\sigma$ be the $h$-distance to $\Gamma$. By~\eqref{eq:vac} and Lemma~\ref{lem:complete},
\[
 h=\mathrm d\sigma^2+h_0+\sigma^2h_2+O(\sigma^3),\qquad\lambda=\kappa\sigma+O(\sigma^3),
\]
so the new metric is $C^{2,a}$ across the collapsed circles for every $a<1$. It is Ricci flat by~\eqref{eq:vac}, hence smooth in harmonic coordinates, and it is complete.

Suppose $W$ has a zero in $\Om^\circ$. By Lemma~\ref{lem:complete} a path in $\{W>0\}$ approaching such a zero leaves every compact set, and so does a path to the chosen end. A large sphere times $S^1$ separates the two, so minimizing geodesics between points far out on both sides converge to a complete minimizing line. By the splitting theorem of \citet{CG71} the manifold is a product $\reals\times P_0$. It has more than one end, so $P_0$ is compact, and the volume of its balls grows at most linearly. But the chosen end contributes volume at least $cr^3$ to a ball of radius $Cr$. This contradiction proves the claim.
\end{proof}

\subsection*{Identifying the static space}
Now $(\Om,h)$ is a complete scalar-flat manifold with one end and compact minimal boundary, and we can apply the Riemannian Penrose inequality to it.

\begin{prop}[The static space]\label{prop:base}
The surface $\Gamma$ is a sphere, and $(\Om,h)$ is isometric to the exterior $\{r\ge2m\}$ of the spatial Schwarzschild metric $W^{-1}\mathrm dr^2+r^2\mathrm d\omega^2$ with $W=1-2m/r$.
\end{prop}
\begin{proof}
After a constant linear change of the coordinates, $h-\delta$ and $\lambda-1$ are $O_2(r^{-q_0})$.

\emph{\textbf{The boundary is outer minimizing.}} Since $h\ge g$ and both metrics induce the same metric on $\Gamma$, Proposition~\ref{prop:selection}(b) shows that every cut enclosing $\Gamma$ has $h$-area at least $|\Gamma|_g=|\Gamma|_h$.

\emph{\textbf{The mass of $h$ is $m$.}} Let $G$ be the Einstein tensor of $h-\delta$ linearized at $\delta$, which is divergence free with trace $-\tfrac12R^{\mathrm{lin}}$. Integrating the divergence of $G$ contracted with the position vector $x$, we get for the ADM flux through large spheres
\[
 \int_{S_r}G(x,n)\dd A=-\tfrac12\int_{S_r}(\partial_jh_{ij}-\partial_ih_{jj})n_i\dd A .
\]
By~\eqref{eq:vac} we may replace $G$ by $\Hess\lambda$ with an error $O(r^{1-2q_0})$. Since $\Delta\lambda=O(r^{-2-2q_0})$ for the flat Laplacian, $\int_{S_r}r\,\partial_r^2\lambda\dd A=-2\int_{S_r}\partial_r\lambda\dd A+o(1)$. The flux of the $h$-harmonic function $\lambda$ equals its flux $\kappa|\Gamma|$ through $\Gamma$. Dividing by $16\pi$ we find that the mass of $h$ is
\[
 \frac{\kappa|\Gamma|}{4\pi}=\frac{16\pi m^2}{16\pi m}=m .
\]

\emph{\textbf{Conclusion.}} Thus equality $m=F(|\Gamma|)$ holds in the Riemannian Penrose inequality for $(\Om,h)$, and \citet[Theorem~1.4]{BL09} identify $(\Om,h)$ with the spatial Schwarzschild exterior of mass $m$ and $\Gamma$ with its horizon. Finally $\lambda$ is the harmonic function with values $0$ on $\Gamma$ and $1$ at infinity, which is $\sqrt{1-2m/r}$.
\end{proof}

\subsection*{The slice}
\begin{proof}[\textbf{Proof of Theorem~\ref{thm:main}}]
For (a) we return to the original data on $\Om$. Since $\Om^\circ$ is simply connected by Proposition~\ref{prop:base}, there is a function $b$ with $\mathrm db=-\mathcal A$. With $T=t+b$, \eqref{eq:static} becomes the Schwarzschild metric $-W\dd T^2+W^{-1}\mathrm dr^2+r^2\mathrm d\omega^2$, and $\Om^\circ$ is the graph $T=b$, with induced metric $g$ and second fundamental form $K$.

To see that this graph extends smoothly to $\Gamma$, we pass to Kruskal coordinates
\[
 U=-L(W)\sqrt W\,e^{-\kappa b},\qquad V=L(W)\sqrt W\,e^{\kappa b},\qquad L(W)=\frac{e^{1/(2(1-W))}}{\sqrt{1-W}} .
\]
If $u>0$ on $\Gamma$, the proof of Lemma~\ref{lem:complete} gives $b=-\epsilon(2\kappa)^{-1}\log W+b_1$ with $b_1$ smooth up to $\Gamma$. For $\epsilon=1$ we get $U=-L W e^{-\kappa b_1}$ and $V=Le^{\kappa b_1}$, a cross-section of the future horizon. For $\epsilon=-1$ the roles of $U$ and $V$ are exchanged, and we get a cross-section of the past horizon. The angular coordinates are constant along the normal geodesics of $\Gamma$ in $h$. In the coordinates $(\lambda,y)$, the blocks of $h$ on $\mathrm d\lambda^2$ and on $\mathrm dy$ are even in $\lambda$ and the mixed block is odd, so these geodesics are invariant under $\lambda\mapsto-\lambda$, and the angular coordinates are smooth functions of $\lambda^2=W$ and $y$. If $u=0$ on $\Gamma$, then $\mathcal A$ is smooth up to $\Gamma$ in the original coordinates, so $b$ is smooth, and $U=V=0$ on $\Gamma$ gives the bifurcation sphere. In all cases the induced metric is $g$ up to the boundary, so the map is an immersion there. It is injective because its projection to $(\Om,h)$ is, and proper because $r\to\infty$ at the end. Since $\Gamma$ encloses $B$, it encloses $S$, and (a) follows.

For (b) we show that $\Gamma=S$. By Proposition~\ref{prop:selection}(a) the connected surface $\Gamma$ either lies in $N\setminus B$ with $H=\trace_\Gamma K=0$ or is a component $S_i$ of $S$. The first case is excluded by hypothesis. In the second case, suppose that $B$ has another component. The interior of $N$ is connected, so a path in it, followed by the end, joins that component to infinity without meeting $S_i$. But $\Gamma=S_i$ separates all of $B$ from the end, a contradiction. Hence $B=S=S_i=\Gamma$, there are no auxiliary spheres, and $M=\Om$.
\end{proof}

\subsection*{Which slices give equality?}
We close with the converse. In the Schwarzschild spacetime of mass $m$, the bifurcation sphere and all cross-sections of the horizon have area $16\pi m^2$. Consider a spacelike slice of the exterior that is bounded by such a sphere $S$ and has invariant mass $m$. It gives equality in~\eqref{eq:penrose} exactly when $S$ has the least area among its enclosing cuts. Outermostness of $S$ does not guarantee this area condition. \citet{Cos26} constructs slices that are static near the bifurcation sphere $S$ and near infinity, and oscillate in between so close to the light cones that a sphere outside $S$ has area less than $16\pi m^2$. No enclosing cut in the open exterior of such a slice is weakly trapped, whatever signs we give its components, and yet the inequality~\eqref{eq:penrose} is strict.

\begin{aiusage}
This work is entirely AI-driven. Prompted by the author, OpenAI's GPT~6.3 produced the derivations and compared the argument with the earlier work cited here. Anthropic's Claude then helped write the text, checked the argument, and compared it with related work.
\end{aiusage}

\aiacknowledgements

\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\begingroup
\renewcommand{\contentsname}{Appendix contents}
\tableofcontents
\endgroup

\section{Minimizing enclosures}\label{app:min}
\begin{proof}[\textbf{Proof of Lemma~\ref{lem:min}}]
We use sets of finite perimeter in the filled manifold of Section~\ref{sec:selection}.

\emph{\textbf{(a)}} Near infinity $Y=\nabla r/|\nabla r|$ has positive divergence. For a bounded set $T\supset O$ of finite perimeter and almost every large $R$, the Gauss--Green formula gives
\[
 |\partial(T\cap\{r\le R\})|-|\partial T|\le-\int_{T\cap\{r>R\}}\dv Y\dd V .
\]
Truncation thus decreases perimeter, minimizing sequences stay in a compact set, and by compactness in $BV$ and lower semicontinuity minimizers exist and form a compact family. The least perimeter is positive, since a bounded set containing $O$ is neither null nor of full measure. Frontiers are $C^{1,1}$, and smooth and minimal off $B$, by \citet[Theorem~1.3]{HI01}. Filling a bounded component of the complement would remove positive perimeter, so the complement is connected. Pushing a frontier slightly off $B$ and smoothing it gives cuts of almost the same area, and conversely every cut bounds a competitor. Hence the least perimeter is $A(B)$.

\emph{\textbf{(b)}} Let $T_i\to T$ in $\T_B$. The perimeter measures $\sigma_i$ have equal total mass $A(B)$, so $\sigma_i\rightharpoonup\sigma$, and by Gauss--Green $\nu_i\sigma_i\rightharpoonup\nu\sigma$ for the outward normals. Let $Y$ be a continuous compactly supported field that equals $\nu$ on $\partial T$. Then
\[
 \int|\nu_i-Y|^2\dd\sigma_i\to\int(1+|Y|^2-2\langle Y,\nu\rangle)\dd\sigma=0 .
\]
So $\nu_i$ converges to $\nu$ in measure, in the sense of $Y$, and the integrals of continuous functions of the point and the plane converge. The argument applies also to minimizers $T_i$ for metrics $g_{s_i}$ with $s_i\to0$, whose $g$-perimeters tend to $A(B)$.

\emph{\textbf{(c)}} The area of a plane element in $g_s$ is $1+\tfrac s2\trace_\Pi h+O(s^2)$ times its area in $g$. Testing $A_s$ with a fixed $T\in\T_B$ bounds the upper right derivative by $I_T(h)$. For the lower bound we test with minimizers for $g_s$, whose $g$-perimeter is at least $A(B)$, and pass to a limit by (b).

\emph{\textbf{(d)}} If $T,T'\in\T_B$, the union and the intersection contain $O$, and their perimeters add up to at most $2A(B)$. So both are minimizers. If $\partial T$ and $\partial T'$ had different tangent planes at a common point off $B$, the intersection would have a wedge as tangent cone there, which contradicts smoothness of its free part.

For continuity, let $x_i\in\partial T_i\setminus B$ converge to $x\in N\setminus B$, and pass to a limit $T_i\to T$. By the density estimate for minimizers $x\in\partial T$. Near $x$ the frontier $\partial T$ is smooth with multiplicity one, so its area ratio in a small ball is close to one, and by (b) the same holds for $\partial T_i$ around $x_i$. Allard's theorem \citep{All72} then represents $\partial T_i$ near $x$ as graphs bounded in $C^{1,a}$, so their tangent planes at $x_i$ converge to that of $\partial T$ at $x$. Hence the plane is continuous, and $x\in\partial T$ shows that the union is relatively closed.
\end{proof}

\section{Two variations of the constraints}\label{app:variations}
Both lemmas of Section~\ref{sec:selection} on variations are proved here. We start from the conformal formulas. For $\omega>0$ and $(\bar g,\bar K)=(\omega^4g,\omega^2K)$, with $\bar v=\omega^{-2}v$,
\begin{equation}\label{eq:conf}
 \omega^4\bar C(\bar v)=C(v)+8\omega^{-1}(-\Delta\omega+K(v,\nabla\omega)),\qquad \omega^2\bar\theta=\theta+4\omega^{-1}\partial_\nu\omega .
\end{equation}
They follow from $\bar R=\omega^{-4}(R-8\omega^{-1}\Delta\omega)$ and from $\omega^2\bar J=J+4\omega^{-1}K(\nabla\omega,\cdot)$, which we obtain by contracting the change of connection with $K-\tau g$.

\begin{proof}[\textbf{Proof of Lemma~\ref{lem:strict}}]
On a large compact part of $N$ we solve $-\Delta\psi=1$ with $\psi=0$ on the outer sphere and $\partial_\nu\psi=-1$ on $B$. For $L>\max|K|^2/4$ the function $\phi_1=(1-e^{-L\psi})/L$ satisfies
\[
 -\Delta\phi_1-|K||\mathrm d\phi_1|=e^{-L\psi}(1+L|\mathrm d\psi|^2-|K||\mathrm d\psi|)>0,
\]
and $\partial_\nu\phi_1<0$ on $B$. On the end, $\phi_2=r^{-1}-r^{-1-\gamma}$ is positive and decreasing for large $r$, and
\[
 -\Delta\phi_2-|K||\mathrm d\phi_2|=\gamma(1+\gamma)r^{-3-\gamma}+O(r^{-3-q})>0 .
\]
To join them, we fix two large radii $R_1<R_2$ and choose $C_0$ and a constant $b_0$ so that $\phi_1+b_0<C_0\phi_2-1$ near $R_1$ and $\phi_1+b_0>C_0\phi_2+1$ near $R_2$. In between we take a smooth concave approximation of the minimum of the two functions, which is nondecreasing in both, has partial derivatives adding up to one, and equals the minimum where they differ by at least one. By the chain rule and the triangle inequality the strict inequality survives. For large $C_0$ the result $\phi$ is positive. The statements on $Q$ follow by differentiating~\eqref{eq:conf} at $\omega=1+s\phi$, where at an active vector $C=0$ and $K(v,\nabla\phi)\ge-|K||\mathrm d\phi|$.
\end{proof}

\begin{proof}[\textbf{Proof of Lemma~\ref{lem:normal}}]
We realize a neighborhood of $\supp f$ as the slice $z=0$ of a Lorentzian metric $-\mathrm dz^2+g_z$ with $g_z=g+2zK+z^2L_\eta$, and choose the symmetric tensor $L_\eta$ so that its Einstein tensor $G_\eta$ behaves well. With $n=\partial_z$, the constraints fix $G_\eta(n,n)=\mu$ and $G_\eta(n,\cdot)=J$ at $z=0$. The spatial part is $L_\eta-(\trace L_\eta)g$ plus terms that depend only on $g$ and $K$, and $L\mapsto L-(\trace L)g$ is invertible. So we can prescribe
\[
 (G_\eta)_{ij}=D_\eta:=\frac{J\otimes J}{\mu+\eta}\qquad\text{at }z=0 .
\]
As $\eta\downarrow0$, $D_\eta$ converges in $C^1$ on compact sets to $D_0=J\otimes J/\mu$, understood as zero where $\mu=0$. Indeed $|D_\eta|\le\mu$ and $|\nabla D_\eta|\le2|\nabla J|+|\mathrm d\mu|$, and since $\mu\ge|J|$, both $\mathrm d\mu$ and $\nabla J$ vanish at zeros of $\mu$.

Let $v$ be active at $x$ and $l=n+v$. We claim that the limit $G_0$ satisfies $G_0(\cdot,l)=0$ and $(\nabla_iG_0)(\cdot,l)=0$ at $x$ for spatial $i$. If $\mu(x)=0$, then $G_0$ and its spatial derivatives vanish there. If $\mu(x)>0$, then $G_0=\mu^{-1}a\otimes a$ with $a(n)=\mu$ and $a=J$ on spatial vectors. This covector is nonnegative on future causal vectors, and $a(l)=\tfrac12C(v)=0$. Extending $l$ along a spatial curve by parallel transport in the spacetime, we keep it future null, so $a(l)\ge0$ has a minimum at $x$ and its derivative vanishes, which proves the claim. The contracted Bianchi identity now gives
\begin{equation}\label{eq:bianchi}
 (\nabla_nG_\eta)(n,l)=\nlsum_i(\nabla_{e_i}G_\eta)(e_i,l)\to0
\end{equation}
uniformly on active vectors over compact sets, since the connection at $z=0$ is independent of $\eta$.

Finally we move the slice along the graphs $z=sf(x)$. The induced data vary by $h=2fK$ and $p_\eta=\Hess f+fL_\eta$, the normal varies by $\nabla f$, and the transported vector $l$ by $\nabla f+v(f)n$. Hence the derivative of $\tfrac12C(v)=G_\eta(n,l)$ is
\[
 f(\nabla_nG_\eta)(n,l)+G_\eta(\nabla f,l)+J(\nabla f)+\mu\,v(f).
\]
The first term tends to zero by~\eqref{eq:bianchi} and the second because $G_0(\cdot,l)=0$. The last two cancel, since at an active vector either $\mu=0$ and $J=0$, or $J=-\mu v^\flat$.
\end{proof}

\end{document}